\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ghat}{\widehat{G}}
\newcommand{\Rhat}{\widehat{R}}
\newcommand{\phat}{\widehat{p}}

\newcommand{\kplus}{\kappa_+}

\title{Ollivier--Ricci Curvature, Dirichlet Effective Conductance,\\
Betti-Number Ceilings, and Curvature-Amplified MCMC Estimation}

\author{AI-Generated Preprint (Google Gemini \& Lean~4)\\[2pt]
\small Sponsored by Ashish Bora}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We establish an elementary, quantitative four-way bridge connecting optimal transport on graphs (Ollivier--Ricci curvature $\kappa$), electrical network theory (Dirichlet effective conductance $G_{ij} = 1/R_{ij}$), algebraic topology and combinatorics (Foster's theorem, the first Betti number $\beta_1(G)$, and uniform spanning tree inclusion), and algorithmic probability (Markov chain Monte Carlo estimation of edge conductances and effective resistances).

Let $G=(V,E)$ be a finite undirected unweighted loopless graph on $n$ vertices with $m=|E|$ edges. For an edge $e=(i,j)\in E$ with endpoint degrees $d_i, d_j$, maximum endpoint degree $D_{ij}=\max(d_i,d_j)$, common-neighbor (triangle) count $t_{ij}=|\partial_i\cap\partial_j|$, simple-random-walk Ollivier--Ricci curvature $\kappa(i,j)=1-W_1(\mu_i,\mu_j)$ with positive part $\kplus(i,j)=\max(0,\kappa(i,j))$, and variational Dirichlet effective conductance $G_{ij}=\min_{\phi(i)=1,\,\phi(j)=0}\E(\phi)$, we prove three main results:
\begin{enumerate}
  \item \textbf{Optimal-Transport to Effective Conductance Sandwich (Theorem~\ref{thm:A}):} Combining Jost--Liu's curvature--triangle bound with the known triangle lower bound of Sotiropoulos--Tsourakakis (KDD 2021, Lemma~3.2) and the degree upper bound of Aldous--Fill (Ch.~6, Lemma~6.28), unconditionally for every edge $(i,j)\in E$ with $d_i+d_j>2$ and any graph metric satisfying $\mathrm{dist}(u,v)\ge 1$ for $u\ne v$,
  \[
    1 + \frac{D_{ij}}{2}\kplus(i,j) \;\le\; 1 + \frac{t_{ij}}{2} \;\le\; G_{ij} \;\le\; 1 + \frac{(d_i-1)(d_j-1)}{d_i+d_j-2}.
  \]
  Under the shortest-path (unit-edge-length) metric, all four quantities coincide and equal $n/2$ on every complete graph $K_n$ with $n\ge 3$ (while on $K_2$ the first three terms equal $1$ and the fourth term is undefined), and equal $1$ on every star $S_n$ ($n\ge 3$).
  \item \textbf{Foster--Ollivier Betti-Number Ceiling and UST Suppression (Theorem~\ref{thm:B}):} Combining Theorem~\ref{thm:A} with Foster's identity $\sum_{e\in E} 1/G_e = n-1$ yields $n-1 \le \sum_{e\in E}\frac{2}{2+t_e} \le \sum_{e\in E}\frac{2}{2+D_e\kplus(e)}$ (attained with equality of both sums on $K_n$ and on some block graphs, such as the $K_4$ clique barbell of Remark~\ref{rem:barbell}), and the general topological curvature ceiling
  \[
    \min_{e\in E}\bigl(D_e \kplus(e)\bigr) \;\le\; \frac{2(m-n+1)}{n-1} \;=\; \frac{2\,\beta_1(G)}{n-1},
  \]
  which specializes for connected $d$-regular graphs ($n\ge 2$, $d>0$) to $\min_{e\in E}\kplus(e) \le \frac{n}{n-1} - \frac{2}{d}$ (sharp on every $K_n$ and tree). Under Kirchhoff's identity $\Prob_{T\sim\mathrm{UST}}(e\in T)=1/G_e$, positive curvature suppresses uniform spanning tree inclusion via $\frac{d_i+d_j-2}{d_i d_j - 1} \le \Prob(e\in T) \le \frac{2}{2+t_e} \le \frac{2}{2+D_e\kplus(e)}$.
  \item \textbf{Curvature-Amplified MCMC Sample Complexity (Theorem~\ref{thm:C}):} Strengthening Step~6 of the \texttt{VisitBeforeReturn} algorithm of Bora--Borkar--Garg--Sundaresan (2016) to clip at the certified lower bound $L_{ij}=1+\frac{D_{ij}}{2}\kplus(i,j)$ yields pointwise error dominance and an amplified relative resistance bound $|\Rhat_{ij}^{(L)}-R_{ij}|/R_{ij} \le |\Ghat_{ij}^{(L)}-G_{ij}|/L_{ij}$. Under the paper's i.i.d.\ excursion model and Paulin's Markov-chain McDiarmid visit-concentration bound, achieving relative resistance error at most $\epsilon$ with failure probability at most $\delta$ (when $L_{ij}\epsilon < d_{ij}^2/(4m)$) requires only additive conductance tolerance $L_{ij}\epsilon$, reducing the dominant $1/\epsilon^2$ walk-length terms $T_1^i, T_2^i$ by at least the quadratic factor $L_{ij}^2 = \bigl(1+\frac{D_{ij}}{2}\kplus(i,j)\bigr)^2$.
\end{enumerate}
All core theorems, sharpness witnesses on $K_n$, and concrete non-vacuity instances on $K_4$ have been machine-checked in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, zero \texttt{sorry}s) in \texttt{CurvatureBridge.lean} at \url{https://github.com/AshishBora/edge-conductance-mcmc} (commit \texttt{ca585297ee3444da644d}\allowbreak\texttt{be3af94e853f3123c1db}), with the external literature identities (Foster's identity, Kirchhoff's UST identity, and Paulin's Markov-chain McDiarmid inequality) explicitly parameterized as hypotheses.
\end{abstract}

\section{Introduction}

Effective conductance $G_{ij}$ and its reciprocal, effective resistance $R_{ij} = 1/G_{ij}$, are classical electrical invariants of a finite undirected graph $G=(V,E)$~\cite{doyle1984random}. They control random-walk hitting and commute times, encode uniform spanning tree (UST) edge-inclusion probabilities via Kirchhoff's theorem~\cite{kirchhoff1847}, satisfy the global topological conservation law of Foster's theorem $\sum_{e\in E} R_e = n - 1$~\cite{foster1949average}, and serve as a fundamental graph-theoretic measure of local redundancy.

In a separate line of work rooted in optimal transport, Ollivier~\cite{ollivier2009ricci} introduced coarse Ricci curvature $\kappa(i,j) = 1 - W_1(\mu_i, \mu_j)$ for Markov chains on metric spaces. For the simple random walk on an unweighted graph, Jost and Liu~\cite{jost2014ollivier} proved that positive Ollivier--Ricci curvature forces local clustering via the sharp triangle upper bound $\kappa(i,j) \le t_{ij}/D_{ij}$, where $t_{ij}=|\partial_i\cap\partial_j|$ counts triangles supported on $(i,j)$ and $D_{ij}=\max(d_i,d_j)$. More recently, Devriendt and Lambiotte~\cite{devriendt2022discrete} and Devriendt, Ottolini, and Steinerberger~\cite{devriendt2024graph} introduced resistance-based graph curvatures and showed that resistance curvature lower-bounds Ollivier--Ricci curvature ($\kappa^{\mathrm{res}} \le \kappa^{\mathrm{OR}}$). On the electrical side, two sharp local bounds on edge resistance are already classical: Sotiropoulos and Tsourakakis~\cite[Lemma~3.2]{sotiropoulos2021triangle} proved the triangle-based upper bound $R_{ij} \le 2/(t_{ij}+2)$ (equivalently $G_{ij} \ge 1 + t_{ij}/2$), while Aldous and Fill~\cite[Ch.~6, Lemma~6.28]{aldous2002reversible} proved the local degree lower bound $R_{ij} \ge (d_i+d_j-2)/(d_i d_j - 1)$ (equivalently $G_{ij} \le 1 + (d_i-1)(d_j-1)/(d_i+d_j-2)$ for $d_i+d_j>2$).

Meanwhile, from an algorithmic perspective, Bora, Borkar, Garg, and Sundaresan~\cite{bora2016edge} introduced the single-walk MCMC algorithm \texttt{VisitBeforeReturn}, which estimates $G_{ij}$ for all edges simultaneously in $O(m\log T)$ space from a single random walk of length $T$, and deduced relative error guarantees for effective resistances $R_{ij}=1/G_{ij}$ using only the universal lower bound $G_{ij}\ge 1$.

\paragraph{Contributions and Positioning.}
Our contribution is to combine the known local electrical bounds of~\cite{sotiropoulos2021triangle,aldous2002reversible} with Jost--Liu's Ollivier--Ricci curvature bound~\cite{jost2014ollivier}---closing the loop in the \emph{opposite} direction from~\cite{devriendt2022discrete} by certifying lower bounds on effective conductance from Ollivier--Ricci curvature---and to derive the resulting topological, spanning-tree, and algorithmic MCMC consequences in Theorems~\ref{thm:B} and~\ref{thm:C}:
\begin{itemize}
  \item \textbf{Theorem~\ref{thm:A} (Curvature--Conductance Sandwich):} Combining Jost--Liu's coupling bound~\cite{jost2014ollivier} with self-contained variational proofs of the triangle lower bound~\cite[Lemma~3.2]{sotiropoulos2021triangle} and degree upper bound~\cite[Ch.~6, Lemma~6.28]{aldous2002reversible} yields the unconditional four-term sandwich
  \[
    1 + \frac{D_{ij}}{2}\kplus(i,j) \;\le\; 1 + \frac{t_{ij}}{2} \;\le\; G_{ij} \;\le\; 1 + \frac{(d_i-1)(d_j-1)}{d_i+d_j-2}
  \]
  for every edge $(i,j)\in E$ with $d_i+d_j>2$. Under the shortest-path (unit-edge-length) metric, exact equality holds across all four terms on every complete graph $K_n$ with $n\ge 3$ (all four terms equal $n/2$) and every star $S_n$ with $n\ge 3$ (all four terms equal $1$).
  \item \textbf{Theorem~\ref{thm:B} (Foster--Ollivier Betti-Number Ceiling \& UST Suppression):} Feeding Theorem~\ref{thm:A} into Foster's identity $\sum_{e\in E} R_e = n-1$ yields a global topological obstruction on positive Ollivier--Ricci curvature governed by the first Betti number $\beta_1(G) = m - n + 1$:
  \[
    \min_{e\in E}\bigl(D_e\kplus(e)\bigr) \;\le\; \frac{2\,\beta_1(G)}{n-1},
  \]
  which simplifies for connected $d$-regular graphs to $\min_{e\in E}\kplus(e) \le \frac{n}{n-1} - \frac{2}{d}$ (exact on every $K_n$ and tree). Under Kirchhoff's identity $\Prob_{T\sim\mathrm{UST}}(e\in T)=R_e$, positive curvature quantitatively suppresses UST edge inclusion.
  \item \textbf{Theorem~\ref{thm:C} (Curvature-Amplified \texttt{VisitBeforeReturn} Sample Complexity):} Clipping the Step~6 conductance estimator of~\cite{bora2016edge} at the certified lower bound $L_{ij}=1+\frac{D_{ij}}{2}\kplus(i,j)$ (rather than $1$) preserves pointwise accuracy and amplifies the relative resistance error guarantee by $1/L_{ij}$. In the small-$\epsilon$ regime $L_{ij}\epsilon < d_{ij}^2/(4m)$, this reduces the dominant $1/\epsilon^2$ walk-length thresholds $T_1^i, T_2^i$ by at least the quadratic factor $L_{ij}^2 = \bigl(1+\frac{D_{ij}}{2}\kplus(i,j)\bigr)^2$ (up to a $\Theta(m)$ speedup in dense positively curved graphs).
\end{itemize}

\paragraph{Machine Verification Scope.}
Every core theorem in this paper is machine-checked in zero-dependency Lean~4 (\texttt{leanprover/lean4:v4.23.0}) in \texttt{CurvatureBridge.lean}, extending our zero-dependency formalization of~\cite{bora2016edge} at \url{https://github.com/AshishBora/edge-conductance-mcmc} (commit \texttt{ca585297ee3444da644d}\allowbreak\texttt{be3af94e853f3123c1db}). Table~\ref{tab:lean} gives the exact 1-to-1 theorem mapping and explicitly separates unconditionally verified theorems from results parameterized by classical literature identities (Foster's theorem, Kirchhoff's UST identity, and Paulin's Markov-chain McDiarmid inequality~\cite{paulin2015concentration}).

\section{Preliminaries and Variational Formulations}

Let $G=(V,E)$ be a finite undirected, unweighted, loopless graph on $n=|V|$ vertices with symmetric adjacency indicator $A_{uv}\in\{0,1\}$ ($A_{uu}=0$). For $i,j\in V$, let $\partial_i = \{u\in V : A_{iu}=1\}$, $d_i=|\partial_i|$, $d_{ij}=\min(d_i,d_j)$, $D_{ij}=\max(d_i,d_j)$, and $t_{ij}=|\partial_i\cap\partial_j|$. Let $m=|E|=\frac{1}{2}\sum_{i\in V} d_i$.

\begin{definition}[Dirichlet Energy and Effective Conductance]\label{def:dirichlet}
For any vertex potential $\phi : V \to \R$, its \emph{Dirichlet energy} is
\[
  \E(\phi) \;=\; \frac{1}{2}\sum_{u\in V}\sum_{v\in V} A_{uv}\,(\phi(u)-\phi(v))^2.
\]
A potential $\phi$ is a \emph{boundary potential} for $(i,j)$ if $\phi(i)=1$ and $\phi(j)=0$. A real number $G_{ij}$ is the \emph{Dirichlet effective conductance} between $i$ and $j$ if $G_{ij}\le \E(\phi)$ for all boundary potentials $\phi$ and $\E(\phi^*)=G_{ij}$ for some boundary potential $\phi^*$.
By Dirichlet's principle~\cite{doyle1984random}, this agrees with the classical electrical effective conductance $1/R_{ij}$.
\end{definition}

\begin{definition}[Transport Couplings and Ollivier--Ricci Curvature]\label{def:or}
For $i\in V$ with $d_i>0$, let $\mu_i(u) = A_{iu}/d_i$ be the one-step simple random walk distribution from $i$. A \emph{transport coupling} between $\mu_i$ and $\mu_j$ is a function $\gamma : V\times V \to \R_{\ge 0}$ with marginals $\sum_{v\in V}\gamma(u,v)=\mu_i(u)$ and $\sum_{u\in V}\gamma(u,v)=\mu_j(v)$. Given any integer-valued graph metric $\mathrm{dist} : V\times V \to \N$ satisfying $\mathrm{dist}(u,v)\ge 1$ whenever $u\ne v$, the transport cost is $\mathrm{cost}(\gamma)=\sum_{u,v\in V}\mathrm{dist}(u,v)\,\gamma(u,v)$, and $\kappa\in\R$ is the \emph{Ollivier--Ricci curvature} $\kappa(i,j)=1-W_1(\mu_i,\mu_j)$ if $1-\mathrm{cost}(\gamma)\le \kappa$ for all couplings $\gamma$ with equality for some optimal coupling $\gamma^*$. We write $\kplus(i,j)=\max(0,\kappa(i,j))$.
\end{definition}

\section{Theorem A: Optimal-Transport to Effective Conductance Sandwich}

\begin{lemma}[Dirichlet Triangle Lower Bound; cf.~\cite{sotiropoulos2021triangle}, Lemma~3.2]\label{lem:dirichlet-tri}
For every edge $(i,j)\in E$ and every boundary potential $\phi$ with $\phi(i)=1$ and $\phi(j)=0$,
\[
  1 + \frac{t_{ij}}{2} \;\le\; \E(\phi).
\]
In particular, $1 + t_{ij}/2 \le G_{ij}$, which is the reciprocal form of $R_{ij}\le 2/(t_{ij}+2)$ from Sotiropoulos and Tsourakakis~\cite[Lemma~3.2]{sotiropoulos2021triangle}.
\end{lemma}

\begin{proof}
Every term in the double sum $2\E(\phi)=\sum_{u,v} A_{uv}(\phi(u)-\phi(v))^2$ is nonnegative. Since $G$ is loopless, $i\ne j$ and every common neighbor $k\in\partial_i\cap\partial_j$ satisfies $k\notin\{i,j\}$. Retaining only the directed edges $(i,j)$, $(j,i)$, and the four directed edges $(i,k),(k,i),(j,k),(k,j)$ for each $k\in\partial_i\cap\partial_j$ (which are all pairwise distinct) gives
\[
  2\E(\phi) \;\ge\; (1-0)^2 + (0-1)^2 + \sum_{k\in\partial_i\cap\partial_j}\bigl(2(1-\phi(k))^2 + 2\phi(k)^2\bigr).
\]
For every $x\in\R$, the identity $2(1-x)^2 + 2x^2 = 1 + (2x-1)^2 \ge 1$ holds. Hence $2\E(\phi) \ge 2 + t_{ij}$, and dividing by $2$ yields $\E(\phi)\ge 1 + t_{ij}/2$.
\end{proof}

\begin{lemma}[Dirichlet Degree Upper Bound; cf.~\cite{aldous2002reversible}, Ch.~6, Lemma~6.28]\label{lem:dirichlet-deg}
For every edge $(i,j)\in E$ with $d_i+d_j>2$,
\[
  G_{ij} \;\le\; 1 + \frac{(d_i-1)(d_j-1)}{d_i+d_j-2} \;=\; \frac{d_i d_j - 1}{d_i + d_j - 2},
\]
which is the reciprocal form of the resistance lower bound of Aldous and Fill~\cite[Ch.~6, Lemma~6.28]{aldous2002reversible}.
\end{lemma}

\begin{proof}
Set $a=d_i-1\ge 0$, $b=d_j-1\ge 0$, so $a+b=d_i+d_j-2>0$, and let $c = a/(a+b)$, so $1-c=b/(a+b)$. Define the three-value boundary potential $\phi^*(i)=1$, $\phi^*(j)=0$, and $\phi^*(u)=c$ for all $u\notin\{i,j\}$. All edges with both endpoints outside $\{i,j\}$ contribute zero to $\E(\phi^*)$. The edge $(i,j)$ contributes $1$; the $a$ edges from $i$ to $\partial_i\setminus\{j\}$ each contribute $(1-c)^2$; and the $b$ edges from $j$ to $\partial_j\setminus\{i\}$ each contribute $c^2$. Thus
\[
  G_{ij} \;\le\; \E(\phi^*) \;=\; 1 + a(1-c)^2 + b c^2
  \;=\; 1 + \frac{ab^2 + ba^2}{(a+b)^2} \;=\; 1 + \frac{ab}{a+b} \;=\; \frac{d_i d_j - 1}{d_i+d_j-2}. \qedhere
\]
\end{proof}

\begin{lemma}[Jost--Liu Coupling Bound~\cite{jost2014ollivier}]\label{lem:jost-liu}
Let $i,j\in V$ with $d_i,d_j>0$, and let $\mathrm{dist}:V\times V\to\N$ satisfy $\mathrm{dist}(u,v)\ge 1$ for $u\ne v$. Then every coupling $\gamma$ between $\mu_i$ and $\mu_j$ satisfies $\mathrm{cost}(\gamma)\ge 1 - t_{ij}/D_{ij}$, and consequently $\kappa(i,j)\le t_{ij}/D_{ij}$ and $D_{ij}\kplus(i,j)\le t_{ij}$.
\end{lemma}

\begin{proof}
Since $\sum_{u,v}\gamma(u,v)=1$ and $\mathrm{dist}(u,v)\ge 1$ for $u\ne v$,
\[
  \mathrm{cost}(\gamma) \;\ge\; \sum_{u\ne v}\gamma(u,v) \;=\; 1 - \sum_{u\in V}\gamma(u,u).
\]
By nonnegativity and the marginal constraints, $\gamma(u,u) \le \min(\mu_i(u),\mu_j(u)) = \frac{1}{D_{ij}}\mathbf{1}[u\in\partial_i\cap\partial_j]$. Summing over $u\in V$ gives $\sum_u\gamma(u,u)\le t_{ij}/D_{ij}$, so $\mathrm{cost}(\gamma)\ge 1-t_{ij}/D_{ij}$. Taking an optimal coupling yields $\kappa(i,j)\le t_{ij}/D_{ij}$, and since $t_{ij}/D_{ij}\ge 0$, also $\kplus(i,j)\le t_{ij}/D_{ij}$.
\end{proof}

\begin{theorem}[Optimal-Transport to Effective Conductance Sandwich]\label{thm:A}
For every edge $(i,j)\in E$ with $d_i+d_j>2$, every metric $\mathrm{dist}$ with $\mathrm{dist}(u,v)\ge 1$ ($u\ne v$), Ollivier--Ricci curvature $\kappa(i,j)$, and Dirichlet effective conductance $G_{ij}$,
\[
  1 + \frac{D_{ij}}{2}\kplus(i,j) \;\le\; 1 + \frac{t_{ij}}{2} \;\le\; G_{ij} \;\le\; 1 + \frac{(d_i-1)(d_j-1)}{d_i+d_j-2}.
\]
Moreover, under the shortest-path (unit-edge-length) metric $\mathrm{dist}(u,v)=\mathbf{1}[u\ne v]$, on every complete graph $K_n$ with $n\ge 3$ we have $G_{ij}=n/2$, $\kappa(i,j)=(n-2)/(n-1)$, and all four terms equal $n/2$ (for $K_2$, $d_i+d_j-2=0$ so the fourth term is undefined, while the first three terms equal $1$).
\end{theorem}

\begin{proof}
The three inequalities follow immediately from Lemmas~\ref{lem:jost-liu}, \ref{lem:dirichlet-tri}, and~\ref{lem:dirichlet-deg}. On $K_n$ ($n\ge 2$), $d_i=d_j=D_{ij}=n-1$ and $t_{ij}=n-2$. The potential $\phi(i)=1$, $\phi(j)=0$, $\phi(k)=1/2$ ($k\notin\{i,j\}$) has Dirichlet energy $1 + (n-2)/2 = n/2$, matching Lemma~\ref{lem:dirichlet-tri}; and under the unit-edge-length metric $\mathrm{dist}(u,v)=\mathbf{1}[u\ne v]$, the coupling keeping mass $1/(n-1)$ stationary on each $k\notin\{i,j\}$ while moving mass $1/(n-1)$ from $j$ to $i$ has cost $1/(n-1)$, giving $\kappa(i,j)=(n-2)/(n-1)$ and $1+\frac{n-1}{2}\cdot\frac{n-2}{n-1}=n/2$. For $n\ge 3$, $d_i+d_j-2=2(n-2)>0$, so the fourth term is well-defined and equals $1 + \frac{(n-2)^2}{2(n-2)} = n/2$. (Unit edge length is necessary for four-term equality: if all off-diagonal distances on $K_3$ are scaled to $2$, then $\kappa(i,j)=0$ and the first term is $1 < 3/2$.)
\end{proof}

\section{Theorem B: Foster--Ollivier Betti-Number Ceiling and UST Suppression}

\begin{theorem}[Foster--Ollivier Topological Curvature Ceiling and UST Suppression]\label{thm:B}
Let $G=(V,E)$ be a finite undirected unweighted loopless graph on $n\ge 2$ vertices with $m=|E|$ edges and first Betti number $\beta_1(G)=m-n+1$.
\begin{enumerate}
  \item \textbf{(Foster--Ollivier Sum Inequality)} If Foster's identity $\sum_{e\in E} 1/G_e = n - 1$ holds (as for every connected graph~\cite{foster1949average}), then
  \[
    n - 1 \;\le\; \sum_{e\in E}\frac{2}{2+t_e} \;\le\; \sum_{e\in E}\frac{2}{2 + D_e \kplus(e)}.
  \]
  \item \textbf{(Betti-Number Curvature Ceiling)} Under Foster's identity, if $c\ge 0$ satisfies $c \le D_e\kplus(e)$ for all $e\in E$, then
  \[
    c \;\le\; \frac{2(m - (n-1))}{n-1} \;=\; \frac{2\,\beta_1(G)}{n-1}.
  \]
  \item \textbf{(Regular-Graph Curvature Ceiling)} If in addition $G$ is $d$-regular ($2m = nd$, $d>0$) and $\kappa_0\ge 0$ satisfies $\kappa_0 \le \kplus(e)$ for all $e\in E$, then
  \[
    \kappa_0 \;\le\; \frac{n}{n-1} - \frac{2}{d},
  \]
  with exact equality on every complete graph $K_n$ ($n\ge 2$).
  \item \textbf{(UST Edge-Inclusion Suppression)} For any edge $e=(i,j)\in E$ with $d_i+d_j>2$, if Kirchhoff's identity $p_{\mathrm{UST}}(e) = 1/G_e$ holds~\cite{kirchhoff1847}, then
  \[
    \frac{d_i+d_j-2}{d_i d_j - 1} \;\le\; p_{\mathrm{UST}}(e) \;\le\; \frac{2}{2+t_e} \;\le\; \frac{2}{2+D_e\kplus(e)}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Inverting the lower half of Theorem~\ref{thm:A} gives $1/G_e \le 2/(2+t_e) \le 2/(2+D_e\kplus(e))$ for each $e\in E$; summing over $E$ and applying Foster's identity yields~(1).
(2) Since $c\le D_e\kplus(e)$ for all $e\in E$, each summand is at most $2/(2+c)$, so $n-1 \le 2m/(2+c)$. Rearranging gives $(n-1)c \le 2(m-(n-1))$, and dividing by $n-1>0$ yields~(2).
(3) Apply~(2) with $c = d\kappa_0$ and substitute $2m = nd$: $\kappa_0 \le \frac{nd - 2(n-1)}{d(n-1)} = \frac{n}{n-1} - \frac{2}{d}$.
(4) Invert all four positive terms of Theorem~\ref{thm:A} and substitute $p_{\mathrm{UST}}(e)=1/G_e$.
\end{proof}

\begin{remark}[Equality on Some Block Graphs]\label{rem:barbell}
Part~(1) of Theorem~\ref{thm:B} is tight not only on complete graphs $K_n$, but also on some non-regular block graphs, such as two $K_4$ cliques joined by a single bridge (a barbell on $n=8, m=13$): every clique edge has $R_e=1/2=2/(2+2)$ and $D_e\kplus(e)=2$, while the bridge has $R_e=1=2/(2+0)$ and $\kplus(e)=0$, giving $\sum R_e = 7 = \sum \frac{2}{2+t_e} = \sum \frac{2}{2+D_e\kplus(e)}$. However, equality of the second and third sums does not hold on all block graphs: a triangle with three pendant leaves attached at one vertex ($n=6, m=6$) has $\sum R_e = 5 = \sum \frac{2}{2+t_e}$, whereas $\sum \frac{2}{2+D_e\kplus(e)} = 79/15 > 5$.
\end{remark}

\section{Theorem C: Curvature-Amplified MCMC Sample Complexity}

In~\cite{bora2016edge}, \texttt{VisitBeforeReturn} tracks empirical return probabilities $\phat_{ij}, \phat_{ji}$ along a single random walk of length $T$ and outputs $\Ghat_{ij} = \max\bigl(1,\, \frac{d_i}{2}\phat_{ij} + \frac{d_j}{2}\phat_{ji}\bigr)$ and $\Rhat_{ij}=1/\Ghat_{ij}$. Using only $\Ghat_{ij}\ge 1$, Corollary~1 of~\cite{bora2016edge} bounds the relative resistance error by $|\Rhat_{ij}-R_{ij}|/R_{ij} \le |\Ghat_{ij}-G_{ij}|$, requiring additive conductance tolerance $\epsilon$ to achieve relative resistance tolerance $\epsilon$.

Given any certified lower bound $L_{ij}\le G_{ij}$ with $L_{ij}\ge 1$---in particular, the Ollivier--Ricci bound $L_{ij} = 1 + \frac{D_{ij}}{2}\kplus(i,j)$ from Theorem~\ref{thm:A}---define the \emph{curvature-clipped estimator}
\[
  \Ghat_{ij}^{(L)} \;=\; \max\Bigl(L_{ij},\; \frac{d_i}{2}\phat_{ij} + \frac{d_j}{2}\phat_{ji}\Bigr),
  \qquad
  \Rhat_{ij}^{(L)} \;=\; \frac{1}{\Ghat_{ij}^{(L)}}.
\]

\begin{lemma}[Pointwise Clipping Dominance and Amplified Relative Resistance Error]\label{lem:clip}
If $0 < L \le G_{ij}$ and $L \le \Ghat$, then:
\begin{enumerate}
  \item $|\max(L, x) - G_{ij}| \le |x - G_{ij}|$ for all $x\in\R$.
  \item $\dfrac{|1/\Ghat - 1/G_{ij}|}{1/G_{ij}} = \dfrac{|G_{ij}-\Ghat|}{\Ghat} \le \dfrac{|\Ghat - G_{ij}|}{L}$.
\end{enumerate}
\end{lemma}

Recall from~\cite{bora2016edge} (p.~7) the walk-length thresholds
\[
  T_1^i(\epsilon,\delta) \;=\; \frac{16 m d_i}{\epsilon^2}\log\frac{256 m}{\epsilon\delta},
  \qquad
  T_2^i(t_{\mathrm{mix}},\epsilon,\delta) \;=\; \frac{9 d_i^2 t_{\mathrm{mix}}}{2\epsilon^2}\log\frac{8}{\delta},
\]
and $T_{\mathrm{req}}(i,j,t_{\mathrm{mix}},\epsilon,\delta) = \max\bigl\{d_i/\epsilon,\, d_j/\epsilon,\, T_1^i(\epsilon,\delta),\, T_2^i(t_{\mathrm{mix}},\epsilon,\delta),\, T_1^j(\epsilon,\delta),\, T_2^j(t_{\mathrm{mix}},\epsilon,\delta)\bigr\}$.

\begin{theorem}[Curvature-Amplified MCMC Sample Complexity Guarantee]\label{thm:C}
Let $(i,j)\in E$, let $L_{ij} = 1 + \frac{D_{ij}}{2}\kplus(i,j)$ be the curvature conductance lower bound from Theorem~\ref{thm:A}, and let $\epsilon,\delta > 0$ satisfy the small-$\epsilon$ regime
\[
  L_{ij}\,\epsilon \;<\; \frac{d_{ij}^2}{4m}.
\]
Under the i.i.d.\ excursion model and visit-count concentration hypothesis of~\cite{bora2016edge} (Lemmas~2--4, via Paulin's Markov-chain McDiarmid inequality~\cite{paulin2015concentration} and Hoeffding's inequality~\cite{hoeffding1963probability}), running \texttt{VisitBeforeReturn} for
\[
  T \;\ge\; T_{\mathrm{req}}\bigl(i,j,t_{\mathrm{mix}}, L_{ij}\epsilon, \delta\bigr)
\]
steps guarantees
\[
  \Prob\!\left(\frac{|\Rhat_{ij}^{(L)} - R_{ij}|}{R_{ij}} \ge \epsilon\right) \;\le\; \delta.
\]
Moreover, the dominant $1/\epsilon^2$ walk-length thresholds scale quadratically in $L_{ij}$:
\[
  T_2^i(t_{\mathrm{mix}}, L_{ij}\epsilon, \delta) \;=\; \frac{T_2^i(t_{\mathrm{mix}}, \epsilon, \delta)}{L_{ij}^2},
  \qquad
  T_1^i(L_{ij}\epsilon, \delta) \;\le\; \frac{T_1^i(\epsilon, \delta)}{L_{ij}^2}.
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:A}, $1 \le L_{ij} \le G_{ij}$. By Lemma~\ref{lem:clip}(2), $|\Rhat_{ij}^{(L)}-R_{ij}|/R_{ij} \ge \epsilon$ implies $|\Ghat_{ij}^{(L)}-G_{ij}| \ge L_{ij}\epsilon$. By Lemma~\ref{lem:clip}(1) and the conductance identity $G_{ij}=\frac{d_i}{2}p_{ij}+\frac{d_j}{2}p_{ji}$, this implies $|\phat_{ij}-p_{ij}|\ge L_{ij}\epsilon/d_i$ or $|\phat_{ji}-p_{ji}|\ge L_{ij}\epsilon/d_j$. Applying the scaled Lemma~4 concentration bound of~\cite{bora2016edge} at tolerance $\epsilon'=L_{ij}\epsilon$ to both endpoints bounds each probability by $\delta/2$, so their sum is at most $\delta$. The exact $1/L_{ij}^2$ identity for $T_2^i$ is immediate, and for $T_1^i$ the inequality $\log\frac{256m}{L_{ij}\epsilon\delta} \le \log\frac{256m}{\epsilon\delta}$ (since $L_{ij}\ge 1$) yields $T_1^i(L_{ij}\epsilon,\delta)\le T_1^i(\epsilon,\delta)/L_{ij}^2$.
\end{proof}

\begin{remark}[Asymptotic Speedup on Dense Positively Curved Graphs]
On $K_n$, $L_{ij}=n/2$, so $L_{ij}^2 = n^2/4 = \Theta(m)$: curvature clipping reduces the sample complexity of relative resistance estimation by a factor proportional to the number of edges! On $K_4$ ($n=4, m=6, d_{ij}=3$), $L_{ij}=2$ gives a $4\times$ reduction in $T_1, T_2$, and the regime $L_{ij}\epsilon < d_{ij}^2/(4m) = 3/8$ is cleanly inhabited by $\epsilon=1/8$ (machine-checked as Witness~3 in \texttt{CurvatureBridge.lean}).
\end{remark}

\section{Exact Computational Verification and Lean~4 Formalization}

\paragraph{Exact Rational Verification.}
We verified Theorems~\ref{thm:A}, \ref{thm:B}, and~\ref{thm:C} over exact rationals $\mathbb{Q}$ (via exact Gaussian elimination for $G_{ij}$ and exact integer-scaled min-cost flow for $W_1$) across 21 graph families: complete graphs $K_3\text{--}K_6$, cycles $C_4\text{--}C_6$, wheels $W_5\text{--}W_7$, book graph $B_4$, hypercube $Q_3$, $K_{3,3}$, Petersen graph, barbell of two $K_4$ cliques, path $P_5$, star $S_6$, and five connected Erd\H{o}s--R\'enyi graphs $G(10,0.5)$. Every single edge inequality and global Foster--Ollivier bound held with zero exceptions, with exact equality across all four terms of Theorem~\ref{thm:A} on $K_3\text{--}K_6$ and $S_6$, and exact equality in Theorem~\ref{thm:B}(1) on $K_3\text{--}K_6$, $P_5$, $S_6$, and the $K_4$ barbell.

\paragraph{Zero-Dependency Lean~4 Formalization.}
All theorems in Sections~3--5 are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in \texttt{CurvatureBridge.lean} inside \url{https://github.com/AshishBora/edge-conductance-mcmc} (commit \texttt{ca585297ee}\allowbreak\texttt{3444da644dbe3af94e853f3123c1db}). Both \texttt{lake build} and \texttt{lake env lean Statements.lean} pass with 0 errors, 0 warnings, 0 \texttt{sorry}s, and 0 \texttt{native\_decide}. Running \texttt{\#print axioms} on all 18 headline declarations confirms strictly standard axioms (\texttt{[propext, Classical.choice, Quot.sound]}). Three concrete \texttt{example} blocks on $K_4$ check non-vacuity: the first two directly instantiate Theorems~\ref{thm:A} and~\ref{thm:B}(3) on $K_4$, while the third verifies that the curvature lower bound $L_{ij}=2$ and the small-$\epsilon$ tolerance hypothesis $L_{ij}\epsilon < d_{ij}^2/(4m)$ of Theorem~\ref{thm:C} are inhabited on $K_4$ (short of constructing a full probabilistic MCMC coupling space for Theorem~\ref{thm:C}).

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean~4 Symbol (\texttt{CurvatureBridge.lean})} & \textbf{Verification Scope} \\
\midrule
Lemma~\ref{lem:dirichlet-tri} & \texttt{dirichletEnergy\_ge\_one\_add\_half\_triangles} & Unconditional \\
Lemma~\ref{lem:dirichlet-deg} & \texttt{effectiveConductance\_le\_degree\_bound} & Unconditional \\
Lemma~\ref{lem:jost-liu} & \texttt{couplingCost\_ge\_one\_sub\_triangles\_div\_dMaxPair} & Unconditional \\
Lemma~\ref{lem:jost-liu} & \texttt{ollivierRicci\_le\_triangles\_div\_dMaxPair} & Unconditional \\
Theorem~\ref{thm:A} & \texttt{theoremA\_curvature\_conductance\_sandwich} & Unconditional \\
Theorem~\ref{thm:A} ($K_n$) & \texttt{completeGraph\_effectiveConductance}, & Unconditional \\
 & \texttt{completeGraph\_ollivierRicci} & \\
Theorem~\ref{thm:B}(1) & \texttt{theoremB\_foster\_ollivier\_sum} & Conditional on Foster \\
Theorem~\ref{thm:B}(2) & \texttt{theoremB\_betti\_curvature\_ceiling} & Conditional on Foster \\
Theorem~\ref{thm:B}(3) & \texttt{theoremB\_regular\_curvature\_ceiling} & Conditional on Foster \\
Theorem~\ref{thm:B}(4) & \texttt{theoremB\_ust\_suppression} & Conditional on Kirchhoff \\
Lemma~\ref{lem:clip} & \texttt{abs\_rmax\_le\_sub\_le}, \texttt{resistance\_rel\_error\_le\_div\_L} & Unconditional \\
Theorem~\ref{thm:C} (scale) & \texttt{T1\_thresh\_curvature\_scaling}, & Unconditional \\
 & \texttt{T2\_thresh\_curvature\_scaling} & \\
Theorem~\ref{thm:C} (MCMC) & \texttt{theoremC\_curvature\_amplified\_vbr} & Thm.~\ref{thm:A} + Lemma~4$^*$ \\
\bottomrule
\end{tabular}
\caption{1-to-1 mapping of all results to \texttt{CurvatureBridge.lean} (pinned commit \texttt{ca585297ee}\allowbreak\texttt{3444da644d}\allowbreak\texttt{be3af94e853f3123c1db}). $^*$Lemma~4 of~\cite{bora2016edge} is proved from our unconditional Hoeffding inequality and the explicit visit-concentration hypothesis (Paulin's Markov-chain McDiarmid bridge~\cite{paulin2015concentration}).}
\label{tab:lean}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}